\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
\input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{pdftitle={A sharp surplus bound for weighted Bernoulli sums with at most seven terms},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\deltaS}{\frac{3}{256}}
\newcommand{\suppfile}[1]{\nolinkurl{#1}}
\PaperTitle{A sharp surplus bound for weighted Bernoulli sums with at most seven terms}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{29 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(V_1,\ldots,V_m\) be independent Bernoulli variables with common
parameter \(p\), and let \(w_i>0\) sum to one. We give an exact
computer-assisted argument that, when \(m\le7\), \(0<p\le1/3\), and every
\(w_i<p\), the probability of \(\sum_iw_iV_i\ge p\) is at least
\(p+3/256\). The constant is a sharp uniform infimum for each fixed support
size \(4,5,6,7\). The proof reduces all real weights to a finite universe
of shifted downsets. Rational capacity witnesses and a standard monotone
reliability inequality reduce the interval bound to two exact endpoint
checks. A separate polynomial-certificate route checks the same bound.
The surplus yields an explicit restricted Manickam--Mikl\'os--Singhi
consequence for at most seven nonnegative entries.
\end{abstract}
\PaperAssuranceStatus{The principal results are candidate results under
AIM-R v2.6 Accepted \cite{aimr}; its established-status threshold has not
been met. Complete exact finite checks support the argument, while the
general analytic bridges have written proofs and participating AI
examination, without formal verification or qualified human examination.}

\section{The bound and its context}

For a positive probability vector \(w=(w_1,\ldots,w_m)\), define
\[
 F_w(p)=\Prb\!\left(\sum_{i=1}^m w_iV_i\ge p\right),
 \qquad V_i\ \hbox{independent with }\Prb(V_i=1)=p .
\]
The event is non-strict. Its threshold is the mean, since
\(\E\sum_iw_iV_i=p\). Milojevi\'c and Sudakov \cite{ms} conjecture
\(F_w(p)\ge p\) for arbitrary support throughout \(0\le p\le1/3\).
They establish it for all sufficiently small \(p\) \cite{ms}.
A coordinate \(w_i\ge p\) immediately gives this lower bound. The
interesting case has every coordinate below \(p\).

\begin{theorem}[Sharp surplus]\label{thm:main}
Let \(1\le m\le7\), \(w_i>0\), and \(\sum_iw_i=1\). If
\(0<p\le1/3\) and \(w_i<p\) for every \(i\), then
\[
                         F_w(p)\ge p+\deltaS .
\]
For each fixed \(m\in\{4,5,6,7\}\), the infimum of \(F_w(p)-p\)
over these weights and parameters is exactly \(3/256\).
\end{theorem}

The hypotheses force \(m\ge4\). Sharpness is uniform as weights and
\(p\) vary; the statement does not assert the best bound at each fixed
\(p\), or attainment of the infimum. Adding the heavy-coordinate case
gives the following consequence.
\begin{corollary}\label{cor:core}
For every positive probability vector of support at most seven,
\(F_w(p)\ge p\) for \(0\le p\le1/3\).
\end{corollary}
At \(p=0\) the probability is one. Zero weights may be deleted.

The intended reader has elementary finite-probability and extremal-set-system
background. The key idea is to replace a weighted failure event by a member
of a complete finite family universe. Its capacity identifies the left
endpoint at which an inequality must be checked. A reliability inequality
then controls the entire interval. The crux is the complete exact
verification of these endpoint inequalities, rather than a sample of
weights or biases. Sections \ref{sec:capacity}--\ref{sec:finite} explain
this reduction and its finite implementation; Section \ref{sec:sharp}
explains the constant.

First Proof Batch 2, submission A for Problem 3 \cite{firstproof},
reported exhaustive computational evidence through five coordinates
for its equivalent downset statement (3), explicitly as evidence rather
than a proof and without accompanying code or certificates. The present
prospective increment is the sharp quantitative formulation through
seven coordinates, with retained exact evidence. Optimization of closely
related Bernoulli tails appears in Fokkink, Meester and Pelekis
\cite{fmp}; its proved parameter regions do not supply the full interval
used here. The family universe and enumeration/linear-programming
machinery are classical complete-simple-game material \cite{kurz}.
We claim neither a new enumeration method nor a general mechanism for
arbitrary support. The dated, bounded prior-art comparison is in the
supporting record; no exact predecessor for the stated sharp bound was
located there. The limiting example has four main weights approaching
\(1/4\), with any additional weights tending to zero; Section
\ref{sec:sharp} explains why this produces the constant.

\section{From weights to capacity}\label{sec:capacity}

Write \([m]=\{1,\ldots,m\}\). A family \(D\subseteq2^{[m]}\) is a
\emph{downset} if it contains every subset of each member; its members
are called \emph{faces}. It is
\emph{shifted} if replacing \(j\in A\) by an omitted \(i<j\) keeps a set
\(A\in D\) in \(D\). Its product measure is
\[
 \mu_p(D)=\sum_{A\in D}p^{|A|}(1-p)^{m-|A|}.
\]
For a nonempty family define its minimax capacity by
\[
 t(D)=\min_{\substack{a_i\ge0\\\sum_i a_i=1}}\ \max_{A\in D}a(A),
 \qquad a(A)=\sum_{i\in A}a_i.                         \tag{1}
\]
The minimum exists by compactness. We need no convex-hull duality
identity as an additional premise.

\begin{lemma}[Real weights give a strict capacity separation]\label{lem:bridge}
Suppose \(p>0\), \(\sum_iw_i=1\), \(w_i\ge0\), and every \(w_i<p\).
After sorting the weights increasingly, the family
\(D=\{A:w(A)<p\}\) is a shifted downset containing every singleton,
and \(t(D)<p\). Moreover \(F_w(p)=1-\mu_p(D)\).
\end{lemma}
\begin{proof}
Deletion and replacement by a smaller weight preserve the strict failure
inequality. The singleton assertion uses \(w_i<p\). There are finitely
many subsets, so \(c=\max_{A\in D}w(A)<p\). The original vector is
admissible in (1), giving \(t(D)\le c<p\). Complementing the strict
failure event gives exactly the non-strict success event, including
all atoms at equality.
\end{proof}

The allowance of zero coordinates in this lemma is useful: append
\(7-m\) zero weights to a vector of length \(m<7\). For \(p>0\) these
dummy coordinates remain below \(p\), and the random weighted sum is
unchanged. Thus a complete seven-coordinate family assertion suffices
for all lower supports, without pretending that the dummy weights are
positive.

\begin{lemma}[Checkable capacity witnesses]\label{lem:witness}
Let \(D\) contain every singleton, and let \(\mathcal M\) be its maximal
members. Suppose nonnegative rationals \(x_i\) and \(y_A\), \(A\in\mathcal M\),
satisfy
\[
 x(A)\le1\quad(A\in D),\qquad
 \sum_{\substack{A\in\mathcal M\\i\in A}}y_A\ge1\quad(i\in[m]),\qquad
 \sum_i x_i=\sum_{A\in\mathcal M}y_A=T>0 .
\]
Then \(t(D)=1/T\).
\end{lemma}
\begin{proof}
For every admissible \(a\) in (1),
\[
 1\le\sum_{A\in\mathcal M}y_Aa(A)
       \le T\max_{A\in D}a(A).
\]
Conversely \(a=x/T\) is admissible and has \(a(A)\le1/T\).
The two inequalities prove the assertion without trusting an LP
solver's optimality declaration.
\end{proof}

There are two simple exclusions. If a downset omits singleton \(i\),
it omits all sets containing \(i\), so \(\mu_p(D)\le1-p\).
If at most three members cover \([m]\), their \(a\)-weights sum to at
least one for every admissible \(a\), giving \(t(D)\ge1/3\).
Such a family cannot arise in Lemma \ref{lem:bridge} with \(p\le1/3\).
If all singletons belong, then \(t(D)\ge1/m>0\).

\section{An interval bound from exact endpoints}\label{sec:reliability}

We use a standard monotone reliability inequality, related to the
classical reliability-curve principle of Moore and Shannon \cite{moore}.
The following proof states the general Boolean-function form needed here.

\begin{lemma}[Reliability and a concave surplus bound]\label{lem:reliability}
Let \(g:\{0,1\}^m\to\{0,1\}\) be monotone and nonconstant, and put
\(f(p)=\E_p g\). Then
\[
 p(1-p)f'(p)\ge f(p)(1-f(p))\qquad(0<p<1).
                                                               \tag{2}
\]
Fix \(0<t\le u<1\) with \(f(t)>t\), and define
\[
 R=\frac{f(t)(1-t)}{t(1-f(t))}>1,\qquad
 B(p)=\frac{(R-1)p(1-p)}{1+(R-1)p}.
\]
For \(t\le p\le u\),
\[
             f(p)-p\ge B(p)\ge\min\{f(t)-t,B(u)\}.              \tag{3}
\]
\end{lemma}
\begin{proof}
Product-measure variance tensorizes:
\(\Var(g)\le\sum_i\E\Var_i(g)\), where \(\Var_i\) varies coordinate
\(i\) with the others fixed. For completeness, induct on \(m\) using
\[
 \Var(g)=\E_{X_m}\Var_{X'}(g\mid X_m)
             +\Var_{X_m}(\E_{X'}g\mid X_m).
\]
Induction bounds the first term by the contributions \(i<m\).
For the second, the two-point variance formula and Jensen give
\(p(1-p)(\E_{X'}\Delta_m g)^2
 \le p(1-p)\E_{X'}(\Delta_m g)^2=\E\Var_m(g)\).
This proves the inequality.

For monotone Boolean \(g\), each edge difference \(\Delta_i g\)
is zero or one. Consequently
\[
 \E\Var_i(g)=p(1-p)\Prb_p(i\text{ is pivotal}).
\]
Differentiating the finite product-measure polynomial gives
\[
 f'(p)=\sum_i\Prb_p(i\text{ is pivotal}).
\]
Since \(\Var(g)=f(p)(1-f(p))\), this proves (2).

Since \(g\) is nonconstant, it takes both values zero and one. Every
point of the cube has positive product-measure mass for \(0<p<1\),
so \(0<f(p)<1\). Equation (2) says that
\(\log(f(p)/(1-f(p)))-\log(p/(1-p))\) is nondecreasing.
Integrating from \(t\) yields
\(f(p)\ge Rp/(1-p+Rp)\), and subtracting \(p\) gives \(B(p)\).
Finally
\[
 B''(p)=-\frac{2R(R-1)}{(1+(R-1)p)^3}<0 .
\]
A concave function is bounded below by its endpoint chord, and
\(B(t)=f(t)-t\), proving (3).
\end{proof}

Apply the lemma to the upset complementary to a fixed downset \(D\),
so \(f_D(p)=1-\mu_p(D)\). For \(0<t(D)<1/3\), the downset is nonempty and proper: the full
family has capacity one. Thus its complementary indicator is nonconstant.
It is enough to check both
\[
 f_D(t(D))-t(D)\ge\deltaS,\qquad B_D(1/3)\ge\deltaS.             \tag{4}
\]
The first test gives \(f_D(t(D))>t(D)\), as required to have \(R>1\)
in Lemma \ref{lem:reliability}. The second test is essential:
positivity at the first endpoint alone
does not imply this quantitative margin throughout the interval.

The strict restriction \(t(D)<1/3\) is equally essential. On three coordinates, let
\[
 D=\{\varnothing,\{1\},\{2\},\{3\}\}.
\]
Its capacity is \(1/3\) and
\(f_D(1/3)-1/3=-2/27\). Its interval
\(t(D)<p\le1/3\) is empty; imposing (4) there would test a false
strengthening.

\section{The complete finite check}\label{sec:finite}

Here is the finite statement on which the main theorem depends.
\begin{proposition}[Certified finite-family assertion]\label{prop:finite}
Let \(D\) be a shifted downset on seven coordinates containing
every singleton and having \(t(D)<1/3\). Then
\[
       1-\mu_p(D)\ge p+\deltaS\qquad(t(D)\le p\le1/3).
\]
\end{proposition}

We give the completeness argument, predicates and exact outcomes.
The supporting files contain the actual rational witnesses and executable
checks, so this proposition is an exhaustive exact computation with
a written completeness argument, rather than a finite list asserted
on authority.

\paragraph{Enumeration by uniform layers.}
For each \(k=0,\ldots,7\), enumerate all shifted \(k\)-uniform layers.
Encode a subset by the integer whose selected-coordinate bits are one.
A left shift strictly decreases this integer. Generate layers by
appending members in increasing integer order, permitting a member
only when all its left-shift predecessors are already present.
Every output is shifted. Conversely the increasing list of any shifted
layer follows one unique allowed path, proving completeness and
absence of duplicates. This encoding is an implementation of ordinary
subset membership, not an additional mathematical restriction.

For each layer retain its deletion shadow, the union of all its
\((k-1)\)-subsets. Join consecutive layers precisely when the new
shadow is contained in the previous layer. This is exactly closure
under deleting one element; iteration gives full downward closure.
Shifting is already enforced within each rank. Every shifted downset
therefore corresponds to one accepted sequence of layers, including
empty layers and the empty family. No threshold-realizability
filter is imposed.

The counts of uniform layers are
\(2,8,64,352,352,64,8,2\). After joining ranks successively, the
partial-family counts are
\(2,9,129,2875,23809,43142,44314,44315\).
The actual family set, rather than its cardinality alone, is compared
with the retained certificate. Direct enumeration of every family
through four coordinates gives the independent baseline of
168 ordinary downsets and 27 shifted downsets at four coordinates.

\paragraph{Exact witnesses and endpoint predicates.}
The seven-coordinate universe divides into one empty family,
1,172 families with an uncovered coordinate, 42,062 families with
a checked cover by at most three faces, and 1,080 remaining families.
For each remaining family the checker recomputes all faces, maximal
faces and rank counts, then checks the rational witnesses of
Lemma \ref{lem:witness}. If \(r_k\) counts its \(k\)-faces, it evaluates
\[
 f_D(t)=1-\sum_{k=0}^7r_k t^k(1-t)^{7-k},\qquad t=1/T ,
\]
using exact fractions. Each of these 1,080 capacities lies strictly
below \(1/3\). The smallest left-hand endpoint margin is \(3/256\);
the smallest propagated upper-endpoint bound in (4) is \(8/579\).
Since \(8/579>3/256\), Lemma \ref{lem:reliability} proves
Proposition \ref{prop:finite} on the whole interval.

\paragraph{Independent verification routes.}
The production program enumerates the ideals of the deletion and shift poset
and generates rational capacity witnesses and Bernstein coefficients.
The polynomial checker obtains its family universe from a separately
written largest-label slice recursion, compares exact family lists,
and checks capacity feasibility and Bernstein identities on
\([t(D),1/3]\); the separate margin extractor checks that every relevant
coefficient is at least \(3/256\).
The independently written layer/shadow checker reconstructs the universe
as above, verifies the capacity witnesses, and evaluates the two
rational endpoint bounds without reading the polynomial fields.
Both checkers share retained family/witness data and the exact-arithmetic
runtime; neither relies on a discovery solver's declaration of success.
The calibrating totals are
\[
\begin{array}{c|r|r|r|r}
m&\text{all families}&\text{empty}&\text{uncovered}&t<1/3
\\ \hline
5&119&1&26&6\\
6&1173&1&118&55\\
7&44315&1&1172&1080
\end{array}
\]
with all other families certified to have capacity at least \(1/3\).
The nonconstant complete-simple-game totals in Kurz \cite[Table 1]{kurz}
are exactly these total counts minus two. We use the classical
universe to establish a probability inequality, not as a new census.

Both routes use integers and rational arithmetic for every mathematical
predicate. The report records positive baselines and corruption controls
for omissions, duplicates, family replacements, infeasible witnesses,
wrong capacities/ranks and overstated margins. The current complete
replay is available without running a discovery solver.

\begin{proof}[Proof of Theorem \ref{thm:main} and Corollary \ref{cor:core}]
For all-subthreshold weights at \(p>0\), append zero dummy coordinates
if necessary and apply Lemma \ref{lem:bridge} on seven coordinates.
Its failure family has \(t(D)<p\le1/3\), so
Proposition \ref{prop:finite} gives \(F_w(p)\ge p+3/256\).
Sharpness is proved next. If a coordinate is at least \(p\), its
success alone has probability \(p\) and guarantees the required event.
At \(p=0\), success has probability one. These cases prove the corollary.
\end{proof}

\section{Why the constant is sharp}\label{sec:sharp}

A small worked certificate exposes the extremal boundary. On seven
coordinates, let the first three coordinates be free in \(D\), and allow
at most one of the remaining four. Its rank generating polynomial is
\((1+z)^3(1+4z)\). Put \(x_i=0\) on the three free coordinates and
\(x_i=1\) on the other four. Its four maximal faces each contain
the free coordinates and one of the other four; giving each such face
cover weight one supplies the witnesses of Lemma \ref{lem:witness}
with \(T=4\). Thus \(t(D)=1/4\).
Here \(f_D(p)=\Prb(\operatorname{Bin}(4,p)\ge2)\), so
\[
 f_D(1/4)=\frac{67}{256},\quad
 f_D(1/4)-\frac14=\deltaS,\quad R=\frac{67}{63},
 \quad B_D(1/3)=\frac8{579}.
\]
This is a fixed-family endpoint evaluation. It is not the success
probability of four equal weights at the threshold \(p=1/4\),
where singleton successes enter the non-strict event.

For actual positive weights with \(m=4\), choose four weights \(1/4\)
and let \(p\downarrow1/4\) from above. Success requires at least two
successes, giving limiting surplus \(3/256\).
For a fixed \(m=5,6,7\), assign total weight \(\varepsilon\) equally
to \(m-4\) dust coordinates and weight \((1-\varepsilon)/4\)
to each of four main coordinates. Put \(p=1/4+\varepsilon\),
where \(0<\varepsilon<1/12\). One main coordinate and all dust have
weight \(1/4+3\varepsilon/4<p\), while two main coordinates have
weight \((1-\varepsilon)/2>p\). All coordinates are positive and
below \(p\). Success is therefore exactly two or more successes
among the four main coordinates. Letting \(\varepsilon\downarrow0\)
proves the asserted infimum for every fixed support.

\section{A restricted finite-sampling consequence}

\begin{corollary}\label{cor:mms}
Let \(n\ge1792\) and \(1\le k\le n/3\) be integers. Suppose a real
\(n\)-vector sums to zero, has at most seven nonnegative entries,
and all negative entries are equal. At least
\(\binom{n-1}{k-1}\) of its \(k\)-subsets have nonnegative sum.
\end{corollary}
\begin{proof}
Let \(C\le7\) be the number of nonnegative entries \(b_i\), and
scale the common negative value to \(-1\). Then
\(\sum_i b_i=n-C\), and \(w_i=(b_i+1)/n\) are positive and sum to one.
For a uniform \(k\)-subset let \(Y_i\) indicate its inclusion of
distinguished entry \(i\). Its sum equals
\(n\sum_iw_iY_i-k\), so nonnegativity is exactly
\(\sum_iw_iY_i\ge p=k/n\).

If \(w_i\ge p\), inclusion of \(i\) suffices and has probability \(p\).
Otherwise Theorem \ref{thm:main} gives independent-Bernoulli probability
at least \(p+3/256\). The vector \(Y\) has the law of membership in
a fixed \(k\)-set of \(C\) positions sampled without replacement
from \([n]\). Sampling with replacement instead gives independent
Bernoulli(\(p\)) indicators. Couple these samples to agree whenever
the iid positions are distinct. A union bound gives collision
probability at most \(\binom C2/n\le21/n\). Thus the desired
probability is at least \(p+3/256-21/n\ge p\).
Multiply by \(\binom nk\) and use
\(p\binom nk=\binom{n-1}{k-1}\).
\end{proof}

This is a standard sampling application of the surplus. Classical
unrestricted MMS is conjectured for \(n\ge4k\), whereas the present
\(n\ge3k\) application relies on the sparse nonnegative entries and
common negative value. The unrestricted theorem of Chowdhury, Sarkis
and Shahriari \cite[Theorem 1.2]{css} already covers \(n\ge8k^2\), hence
all present cases with \(k\le14\). A potentially additional range has
\(k\ge15\), \(n\ge1792\), and \(3k\le n<8k^2\), under the stated
restrictions. This comparison does not exhaust all known special cases.
The result does not settle unrestricted MMS; it is a finite special case
of the restricted direction discussed in \cite{ms}.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The surplus is proved by the displayed argument only for support
at most seven, common Bernoulli bias \(0<p\le1/3\), and every weight
strictly below that bias. The non-strict success convention cannot
be changed silently. The constant concerns an infimum across weights
and bias. Arbitrary support, a classification of near-extremizers
and a proof avoiding finite enumeration remain separate questions.
No new all-support parameter value follows from this computation.

\paragraph{Research standard, status and verification.}
Preparation follows AIM-R v2.6 Accepted \cite{aimr}. Theorem
\ref{thm:main}, Proposition \ref{prop:finite} and Corollaries
\ref{cor:core} and \ref{cor:mms} retain candidate status. Exact finite
certificates have been checked by separate implementations. The
sorting, completeness, reliability, limit and coupling arguments
are written here and examined by participating AI systems; they
have not been formally checked or examined by a qualified human.
This is the remaining distinction from established status, not
a claim that a known defect has been repaired by agreement.
The trust base includes these mathematical bridges, the supplied
source and data, and the Python integer/rational runtime.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with derivation, programming,
literature assessment, criticism and exposition, building on the
credited First Proof and Claude/Fable research inputs. Robert Barritz
directed the target and scope and retains release and correction
responsibility. Claude (Anthropic) and GPT (OpenAI) provided substantive
adversarial AI review of the R1 manuscript; the supporting report records
their examined scope and the subsequent corrections. No human mathematician
has examined this work.
Participating AI examination is not human peer review; its actual
scope is recorded in the supporting report.

\paragraph{Tools and computational resources.}
The decisive checks use Python standard-library integers and
\texttt{Fraction}, without floating-point mathematical predicates.
Exact rational linear programming was used for witness discovery;
the checkers accept witnesses by feasibility and equal objectives.
No external solver is required for replay. The report gives the
runtime versions and approximate resource requirements. There is
no formal proof-assistant verification.

\paragraph{Reproducibility and supporting material.}
The accompanying \suppfile{sharp_surplus_support_r2.zip} contains
this article's source and an identical PDF, the Verification and
Reproducibility Report (\suppfile{VERIFICATION_REPORT.md}), Public
Research Assurance Record, code, certificates and manifest.
From its extracted root run \texttt{python -B verify.py}; the
entry guide distinguishes integrity inspection, complete exact
replay and deeper regeneration. The support identifies the
reviewed edition and the limitations of the understandability
assessment. This prepared preprint and support have not thereby
been publicly released or peer reviewed.

\paragraph{Reuse and declarations.}
Original material is offered under CC0 1.0 Universal; third-party
material retains its stated rights and attribution. The supporting
rights map identifies the included material and inherited inputs.
No venue-specific declarations are asserted.

\paragraph{Corrections.}
Reports may be submitted at
\href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying the affected statement and edition. Released editions
will be preserved, with substantive corrections linked to the
versions they affect.

\enlargethispage{2\baselineskip}


\begin{thebibliography}{9}
\bibitem{ms}
A. Milojevi\'c and B. Sudakov,
\emph{On the probability a weighted Bernoulli sum exceeds its mean},
arXiv:2606.30287v1 (29 June 2026).
\href{https://arxiv.org/abs/2606.30287v1}{arXiv:2606.30287v1}.

\bibitem{firstproof}
First Proof, \emph{Batch 2, Problem 3, submission A and associated
referee reports}, pinned repository edition
\href{https://github.com/1stproof/batch-2/tree/274625a22e4748d5f9264ba3614353461520bd20}{274625a22e4748d5f9264ba3614353461520bd20}
(2026). Exact source identities and attribution are in the support.

\bibitem{fmp}
R. Fokkink, L. Meester and C. Pelekis,
\emph{Optimizing stakes in simultaneous bets},
ALEA Lat. Am. J. Probab. Math. Stat. \textbf{20} (2023), 153--165.
\href{https://doi.org/10.30757/ALEA.v20-07}{doi:10.30757/ALEA.v20-07};
\href{https://arxiv.org/abs/2002.06804v4}{arXiv:2002.06804v4}.

\bibitem{kurz}
S. Kurz, \emph{On minimum sum representations for weighted voting games},
Ann. Oper. Res. \textbf{196} (2012), 361--369.
\href{https://doi.org/10.1007/s10479-012-1108-3}{doi:10.1007/s10479-012-1108-3}.
Corrected source: \href{https://arxiv.org/abs/1103.1445v2}{arXiv:1103.1445v2}
(2 May 2018), Table 1.

\bibitem{moore}
E. F. Moore and C. E. Shannon,
\emph{Reliable circuits using less reliable relays},
J. Franklin Inst. \textbf{262} (1956), 191--208.
\href{https://doi.org/10.1016/0016-0032(56)90559-2}{doi:10.1016/0016-0032(56)90559-2}.

\bibitem{css}
A. Chowdhury, G. Sarkis and S. Shahriari,
\emph{A new quadratic bound for the Manickam--Mikl\'os--Singhi conjecture},
\href{https://arxiv.org/abs/1403.1844v4}{arXiv:1403.1844v4}
(19 July 2014), Theorem 1.2.

\bibitem{aimr}
R. Barritz, \emph{AI Assisted Mathematical Research Public Release
Standard (AIM-R Standard), v2.6 Accepted} (22 October 2026).
\href{https://doi.org/10.5281/zenodo.23575097}{doi:10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}